\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Boolean definition depth in polynomial calculus}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Boolean Definition Depth in Polynomial Calculus},
  pdfkeywords={proof complexity, polynomial calculus, Boolean extensions, treewidth, Tseitin formulas, clause exchange}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem*{remark*}{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\hl}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{#1}}}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\allowdisplaybreaks[2]

\newcommand{\Ts}{\operatorname{Ts}}
\newcommand{\tw}{\operatorname{tw}}

\newcommand{\cut}{\partial}

\begin{document}
\title{Boolean Definition Depth in Polynomial Calculus}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\vspace{-2.55em}
\begin{abstract}
How deep must binary Boolean definitions be to shorten a proof?
We study polynomial calculus with resolution and certified clause
exchange over fixed finite fields. For Tseitin contradictions on
connected simple graphs of bounded degree with at least two
vertices and treewidth $w$, the minimum degree of a single
odd-characteristic refutation at definition depth at most $d$
is $\Theta(1+w/2^d)$, attainable at cost $N^{O(1)}2^{O(w/2^d)}$
for input length $N$.
For split square tori of side $L$, even with arbitrary degree, queries
and clause exchange across odd characteristics, the logarithm of
minimum cost lies between $\Omega(\log N+x/\log^4(2+x))$
and $O(\log N+x)$ for $x=L/2^d$. A second cubic construction
locates the transition to polynomial cost within $O(\log\log\log N)$
levels at scales reaching $(1-o(1))\log N$. The proof tests
decision trees for written products across fields.
\end{abstract}

\section{What can a new definition save?}\label{sec:intro}
Give each edge of a graph a bit $x_e$. At vertex $v$ require
$\bigoplus_{e\ni v}x_e=b_v$, where the charges $b_v$ sum to one
modulo two. Adding these equations over $\F_2$ cancels every
edge and gives $0=1$. Over an odd field the same cancellation fails.

A prover can keep track of parity on the boundary of a set of
vertices. A boundary of $m$ bits has $2^m$ assignments. Naming
the parity of each group of eight bits reduces the table to
$\lceil m/8\rceil$ columns. Three layers of binary definitions
compute each name. Can we change groups as the boundary moves
without adding three more layers at every step?

Definition depth counts dependencies between names. Inference
chains can be arbitrarily long. We charge for every definition
and inference, allowing shared names and adaptive messages.

\subsection{Results}
All logarithms are binary. Fix a nonempty finite list of finite fields,
including an odd-characteristic field whenever we restrict to odd
characteristics. Let $N$ count literal occurrences in the direct parity
CNF $\Ts(G,b)$ on a connected simple graph with at least two vertices
and odd total charge. A \emph{single} proof uses one certificate.
A \emph{mixed} proof can query bits and exchange certified clauses
between fields (Section~\ref{sec:model}).

\begin{theorem}[Degree and a size upper bound]\label{thm:degree}
Fix a maximum graph degree $\Delta$. Put $w=\tw(G)$ and let $d\ge0$
be an integer. Over any one field of odd characteristic the minimum
formal degree of a single refutation at definition depth at most $d$ is
$\Theta_\Delta(1+w/2^d)$.
The upper bound on degree is achievable over any one of the fixed
fields at cost $N^{O_\Delta(1)}2^{O_\Delta(w/2^d)}$. In characteristic
two, degree at most $\Delta$ and polynomial cost suffice without
definitions.
\end{theorem}

For example, on a bounded-degree family with $w=\Theta(N)$, a single
odd-characteristic proof of degree $O(\log N)$ needs depth at least
$\log N-\log\log N-O(1)$. A depth within an additive constant of this
bound suffices at polynomial cost. Removing the degree restriction is
more difficult. A single long product costs little to write even
when its factors jointly involve the entire input.

\begin{theorem}[One graph at all depths]\label{thm:torus}
On the $L$ by $P$ torus, $P\ge L\ge3$, replace each site by an
incoming and an outgoing vertex joined by an edge. Direct the two
positive coordinate edges out of each site and attach each to the
incoming vertex at its destination. Forget the orientations. The
resulting cubic graph $B(L,P)$ has treewidth $\Theta(L)$.
For any odd total charge let $S_d$ be the least cost of a mixed proof using
only odd characteristics and definitions of depth at most $d$.
With $N=24LP$ and $x=L/2^d$, uniformly in all three parameters,
\begin{equation}\label{eq:curve}
 c\left(\log N+\frac{x}{\log^4(2+x)}\right)
 \le \log(2+S_d)\le C(\log N+x).
\end{equation}
At $d=0$ the divisor $\log^4(2+x)$ can be dropped.
Both lower bounds hold even if the only restriction on the definitions is that each name depends on at most $2^d$
original bits. The upper bound uses a single field.
\end{theorem}

In particular, when $P=L$, put $a=\tfrac12\log N-\log\log N$.
Depth $a+O(1)$ suffices at polynomial cost. Every polynomial-cost
family over odd characteristics needs depth at least $a-4\log\log\log N-O(1)$.
The graph and charges can be fixed before choosing the depth.
Table~\ref{tab:depth} illustrates the difference between degree and
cost on this square family.

\begin{table}[ht]
\centering\small
\caption{Three budgets on $B(L,L)$ over odd characteristics.
The middle column concerns single proofs. The last column allows
mixed proofs. Here $L$ is large and depths are rounded to integers.}
\label{tab:depth}
\begin{tabular}{@{}lll@{}}
\toprule
Definition depth & Least degree & Bounds on $\log(2+S_d)$\\
\midrule
$0$ & $\Theta(L)$ & $\Theta(L)$\\[2pt]
$\tfrac12\log L$ & $\Theta(\sqrt L)$ &
$\Omega(\sqrt L/\log^4 L)$ to $O(\sqrt L)$\\[2pt]
$\log L-\log\log N$ & $\Theta(\log N)$ & $\Theta(\log N)$\\
\bottomrule
\end{tabular}
\end{table}

\begin{theorem}[Prescribing the transition]\label{thm:scales}
For every sufficiently large integer $j$, set $v=\log j$ and take any integer $R$ with
\begin{equation}\label{eq:range}
                 1\le R\le 2^j/(j^4v^{11}).
\end{equation}
There are simple, three-vertex-connected cubic graphs with
$N=\Theta(2^j)$ and treewidth $\Theta(Rjv^5)$ such that for every
odd total charge the following hold.
\begin{enumerate}
\item With only odd characteristics, mixed proofs in which every
name depends on at most $R$ original bits cost $2^{\Omega(jv)}$.
This includes all proofs of definition depth at most $\lfloor\log R\rfloor$.
\item Any one field suffices at polynomial cost and degree $O(\log N)$
with definition depth at most $\log R+5\log v+O(1)$.
\end{enumerate}
All constants are uniform in $R$. Every clause has three literals
and each variable occurs eight times.
\end{theorem}

For $R=2^{\lfloor\beta j\rfloor}$, $0<\beta<1$, the transition is
at $(\beta+o(1))\log N$. Choosing the largest allowed $R$ gives a
necessary depth of $\log N-4\log\log N-11\log\log\log N-O(1)$.
In both cases the two ends of the window differ by
$O(\log\log\log N)$, since $v=\log j$. More precisely, for any
fixed polynomial budget the lower bound excludes the indicated
depths for all sufficiently large $j$, uniformly in $R=R(j)$.
The construction gives one polynomial cost bound. We do not
identify the first successful integer depth for each budget.

\paragraph{How to read the bounds.}
Theorem~\ref{thm:degree} minimizes degree for one certificate.
Theorem~\ref{thm:torus} holds for the same graph at all depths.
In Theorem~\ref{thm:scales} we choose the scale first and construct
a graph for it. Both cost lower bounds allow unbounded formal degree.

\clearpage
\subsection{Related work and proof strategy}
The characteristic dependence of polynomial calculus is classical
\cite{BGIP,AR}. We use polynomial calculus with resolution (PCR),
the twin-variable version \cite{ABRW}.
Impagliazzo, Mouli and Pitassi~\cite{IMP} proved size lower bounds
with extension variables of logarithmic support over finite fields.
For other inputs Dahiya, Mahajan and Mouli~\cite[Theorem~1.2]{DMM}
studied a trade-off between the number and arity of extensions,
allowing arity $n^{1-\varepsilon}$ on $n$ variables. Mouli's correction~\cite{Mouli}
limits the available argument to extensions on pairwise disjoint
sets of original variables. We do not use that result.
Here supports may overlap arbitrarily. Every intermediate name
must meet the support bound, and every gate counts towards total
cost. We impose no separate limit on the number of gates.

Exchange of exclusions of partial assignments also occurs in
the study of synchronized width \cite{Li}. Here we measure what
happens to written certificates when the exchanged literals may
themselves name recursively defined functions.

Treewidth already governs several proofs of Tseitin contradictions.
See the results on regular resolution \cite{IRS}, unrestricted
resolution \cite{IS} and bounded-depth Frege \cite{GIRS}.
H\aa stad and Risse~\cite{HR} developed the grid switching theorem
we use in Section~\ref{sec:switch}. Xiao~\cite{Xiao} studies
bounded-depth Frege with modular connectives on bounded-degree
flow formulas. These Frege depth measures restrict formulas on
proof lines. Here products and inference chains can be arbitrarily
long. Only binary Boolean definitions are depth limited.

For ordinary polynomial calculus a public research index~\cite{PS}
reports degree bounds in terms of carving width and size lower
bounds on grids and graphs with short detours. We include the
depth-zero arguments to handle our encoding and the exchange of
clauses across fields. The main question is how these bounds
change when the proof can define new bits.

XOR splitting and merging already give short extended-resolution
proofs of parity contradictions \cite[Section~4]{Pollitt}. Our
construction in Section~\ref{sec:upper} computes each new group
directly from original bits. Only the \emph{proof} that one table
follows from the preceding one refers to the preceding outputs.
Section~\ref{sec:quot} proves the converse for degree using
a family of local parity solutions. To pass from degree to size,
we first control each named bit by routing and then use grid
switching for whole products. The essential compatibility check is
that the trees chosen separately for $M$ and $zM$ obey multiplication
in a common linear quotient. Sections~\ref{sec:torus}
and~\ref{sec:scale} apply this check. Section~\ref{sec:frege}
places the model among familiar propositional systems.

\section{Proofs with named bits}\label{sec:model}
For each edge $e$ introduce one bit $x_e$. At $v$, the equation
$\bigoplus_{e\ni v}x_e=b_v$ is encoded by forbidding each wrong
tuple on the incident edges. The clause for a tuple is false exactly
on that tuple. Thus a vertex of degree $k$ contributes $k2^{k-1}$
literal occurrences. A connected graph admits a flow with any even
total charge, by setting non-tree edges to zero and solving up a
spanning tree. Consequently every vertex equation is necessary,
since one may place the sole defect at any prescribed vertex.

\begin{definition}[Definitions and support]\label{def:gates}
A fresh bit is specified by a Boolean truth table on at most two
original or earlier bits. Constants are available. Include the full
clausal encoding of the gate, one clause per forbidden input-output
tuple, simplifying constants and tautologies. A name has depth one
plus the largest depth of its inputs. Original bits and constants
have depth zero and nullary gates have depth one. A \emph{support}
of a bit is a set of original bits determining its value on the
entire cube. The depth of a proof is the maximum gate depth, zero
if there are no gates.
\end{definition}

Every name at depth $d$ has a support of size at most $2^d$ by
induction. A support concerns the total function, even on assignments
that violate the input. Otherwise the inconsistency of the input
would make every bit constant.

\begin{definition}[Certificates and messages]\label{def:model}
Use formal variables $z,\bar z$ for each bit. The symbols for a
literal and its negation are interchanged by complementation.
The \emph{mask} $P_C$ of a clause $C$ is the product of the symbols
for the negations of its literals. It indicates falsity of $C$. In particular $P_\varnothing=1$.
A PCR line is a formal polynomial asserted to be zero. The axioms
are $P_C$ for available clauses, $u^2-u$ for either symbol, and
$z+\bar z-1$. The rules are linear combination of two previous
lines and multiplication by one symbol. Products are written out,
with like terms collected. A refutation ends with $1$. Degree means
the largest total degree on a written line, before Boolean reduction.

To send $C$, a field supplies a refutation from the input, declared
gate clauses, earlier available messages and the units falsifying
$C$. A \emph{flat refutation} is a list of such tasks ending with
the empty clause. A tree may also query an available bit and give
the two children the corresponding units. Path units, ancestor
messages and the node's own earlier messages are visible. Each
leaf must send the empty clause under its path assumptions.
A \emph{single} proof consists of just one terminal certificate.
\end{definition}

We also allow explicitly listed cases. For each conjunction of
literal assumptions give a local refutation under those units.
Its conclusion excludes that conjunction. A final paid refutation
uses the exclusions to establish coverage. Cases may overlap and
use earlier unconditional messages. A \emph{mixed proof} means a
complete refutation in these formats, with resolution and weakening
also permitted. A local message list by itself does not suffice.

Cost includes the entire input, gate specifications, clauses,
premise uses, queries, lines, coefficients and monomial factors.
Each field element or symbol occurrence costs one for fixed fields.
Every tree node and case is charged per occurrence. Only explicit
references to available premises permit reuse. Binary indexing
changes cost by at most a polynomial. We remove tautologies and
duplicate literals from clauses. Formal products may contain
repeated or complementary factors.

\Needspace{7\baselineskip}
\begin{lemma}[Two elementary simulations]\label{lem:flatten}
Resolution of width $k$ is simulated with polynomial cost and degree
at most $2k+2$ over any one field. A mixed proof of cost $S$ gives
a flat PCR refutation of cost $(2+S)^{O(1)}$ without increasing definition
depth or support. The latter simulation need not preserve degree.
\end{lemma}
\begin{proof}
For a resolution inference, extend the two parent masks by missing non-pivot
factors until they read $Uz,U\bar z$ for resolvent mask $U$.
Use $U(z+\bar z-1)$ and addition. Weakening is multiplication.
When needed, $z\bar z$ follows by multiplying the complement axiom
by $z$ and subtracting $z^2-z$. A proved mask certifies its clause
by successively removing factors with the falsifying units.

Rename local gates apart and move their acyclic definitions to the
front. Every original assignment extends uniquely. A repeated
query can be bypassed by following its known answer. Discard
contradictory cases, whose exclusions are tautologies. Under a path
$\rho$ replace a message $C$ by $\neg\rho\lor C$, where $\neg\rho$
is the disjunction of negated path literals. Falsifying this guarded
clause supplies the path units and the units falsifying $C$.

Recover a visible ancestor mask from its guarded version by removing
only the extra factors. A unit asserting $u$ supplies $\bar u=0$,
hence $u-1=0$ by complementation. From $uU=0$ subtract $U(u-1)=0$,
built one factor at a time. This gives $U=0$. A shared factor stays
in the mask once. If a path already satisfies a clause, omit the
tautological guarded message. Its original mask follows by multiplying
the appropriate zero unit by the other factors.

Process tasks in dependency order, emitting at most one guarded
task per original task. Sibling exclusions resolve upwards with
one further task per binary join. For explicit cases retain the
final coverage proof. Each use of an earlier guarded clause is a
premise reference followed by at most $S$ factor removals on lines
of length $O(S)$. Its certificate is never recursively copied.
The total cost is polynomial, irrespective of the field choices.
\end{proof}

\section{Changing the groups on a boundary}\label{sec:upper}
Write $\cut A$ for the edges with exactly one endpoint in $A$, and
$b(A)=\bigoplus_{v\in A}b_v$. We use a binary tree with the graph
vertices as its leaves. At the node with leaf set $A$ we want to
prove $\bigoplus_{e\in\cut A} x_e=b(A)$.

\begin{lemma}\label{lem:bags}
There is such a tree with maximum boundary size $W\le\Delta(w+1)$.
\end{lemma}
\begin{proof}
Root a tree decomposition with bags of size at most $w+1$.
Recall that each edge has both endpoints in one bag and the bags
containing any given vertex form a connected subtree. Assign each
vertex to its highest bag. At a bag, merge the completed child
subtrees and the singleton vertices assigned there in any binary
order, ignoring empty sets. Every edge leaving a partial union
meets the bag. Indeed a vertex below the bag and absent from it
occurs only in its own child subtree, so any neighbor outside that
subtree must occur in the bag. Suppressing unary steps gives the
claim.
\end{proof}

\begin{proposition}[Upper half of Theorem~\ref{thm:degree}]\label{prop:up}
For a binary merging tree of maximum boundary $W\ge1$ the claimed upper
bounds hold with $W$ in place of $w$.
\end{proposition}
\begin{proof}
We build a resolution proof and use Lemma~\ref{lem:flatten}. The
following elementary operation will be useful. A clausal consequence
on a constant number of bits from premises on those same bits follows
by a constant-size resolution calculation. We extend the falsifying
partial assignment in all ways, weaken one violated clause per total
assignment and resolve the extra bits away. Conditions can be kept
as extra negated literals throughout a deduction. Only a constant
number of such conditions at a time will be needed for gate comparisons.

At depth zero store all wrong boundary tuples as clauses. For a wrong
parent tuple enumerate the values of the common edges of the two
child boundaries. Every resulting assignment violates a child table,
since common edges cancel in the sum. Weaken the corresponding
clauses and resolve away the common bits. This uses width at most
$2W$ and $2^{O(W)}$ steps per node.

For $d\ge1$ take
\[
 l=2^{\min(d,\lceil\log\max(2,W)\rceil)},\qquad
 a=\lceil W/l\rceil .
\]
Fix slot layouts in advance. Put each boundary bit once into an
array of $a$ groups of $l$ slots, padding with zeros. Choose the
output names from the leaves upwards. Each group uses a complete
binary XOR tree on its slots, with a separate root even for a
zero group. The table excludes the $a$-tuples of outputs whose
parity differs from $b(A)$. At a leaf enumerate its at most
$\Delta$ incident bits. Each assignment either violates the input
or forces every output by propagation through the gates. In the
latter case at least one forced bit rules out each wrong tuple.
Weaken and remove the conditions, using width $a+O_\Delta(1)$.

At a merge, concatenate the two arrays. Each wrong tuple of $2a$
outputs violates a child table. Make the following changes in order.
\begin{enumerate}
\item Replace both copies of each common edge together by two zeros.
\item Transpose slots to obtain the parent array followed by $a$
zero groups.
\end{enumerate}
There are $O(al)$ changes. Each affects at most two groups.
Declare new trees only for these groups, directly on the current
original bits and constants. Keep all unchanged outputs. The first
$a$ outputs in the final array are the parent's names, including
any inherited from a child.

\smallskip
\noindent\textit{Certifying a change.}
Fix the values of the at most two original bits involved. In two
corresponding trees the XOR difference of paired leaves is zero
on untouched slots and a known bit on the other slots. From the
two child differences and the gate clauses derive the parent
difference by the constant-size calculation above. This proves
equality or opposition of the roots under the conditions, using
two clauses for each relation. No gate for a difference is needed.
The XOR of all root differences on touched groups is zero in both
operations. Remove the conditions by enumeration to exclude each
transition violating that parity. The argument covers two changes
within one group and repeated occurrences of a bit.

\smallskip
\noindent\textit{Transferring the table.}
For each wrong new tuple enumerate the old values of the at most
two replaced outputs. Either the transition is excluded or the old
tuple was wrong. Weakening and resolving out the old values gives
the desired clause in width $2a+O(1)$. Zero groups have forced
outputs and can be removed at the end. At the root all outputs
are zero and the total charge is one, yielding a contradiction.
Each affected group needs $O(l)$ new gates. The width throughout
is at most $2a+O_\Delta(1)$, and each change costs $2^{O(a)}$
times a polynomial in $N$. There are linearly many merges,
$al=O(W)$ and $W\le |E(G)|$ for the actual maximum boundary.
No definition is deeper than $\log l\le d$.

In characteristic two, at a vertex of degree $k$, write $M_\eta$
for the indicator monomial of a tuple $\eta$ of incident bits.
From $U(x+\bar x-1)=0$ we can replace $U$ by $Ux+U\bar x$,
forming the multiple by successive symbol multiplications.
Expanding $1$ and each $x_i$ on the missing coordinates gives
$\sum_\eta M_\eta=1$ and $\sum_{\eta_i=1}M_\eta=x_i$. Thus
\[
  \sum_{i=1}^k x_i-b_v
  =\sum_{\eta}\Big(\sum_i\eta_i-b_v\Big)M_\eta
  =\sum_{\eta\ \mathrm{wrong}} M_\eta .
\]
The last masks are input axioms. All lines have degree at most
$k$ locally. Summing the resulting vertex equations gives $1$.
\end{proof}

\begin{example}\label{ex:slots}
Consider two four-slot groups at depth two. A merge can take
the following form, with each row listing the slots of two XOR trees.
\[
\begin{array}{@{}lcc@{}}
 \text{operation}&\text{first group}&\text{second group}\\ \hline
 \text{concatenate}&(x,y,z,0)&(u,y,v,0)\\
 \text{cancel the common bit}&(x,0,z,0)&(u,0,v,0)\\
 \text{move }u&(x,u,z,0)&(0,0,v,0)\\
 \text{move }v&(x,u,z,v)&(0,0,0,0)
\end{array}
\]
Both outputs change by $y$ in the second row, so their XOR is
unchanged. The same holds for each move. In the last row the surviving tree
has leaves $x,u,z,v$ and still has depth two.
\end{example}

\section{A local parity test for degree}\label{sec:quot}
We give a common algebraic test for the lower bounds. It will
also apply to a graph left after some edge variables have been fixed.
Fix an integer $D\ge1$ and a connected graph $G$ of odd total charge.
For every set $Q$ of
at most $3D$ edges suppose we have chosen a component $U_Q$ of
$G-Q$ with the following properties.
\begin{equation}\label{eq:nested}
 Q\subseteq Q'\ \Longrightarrow\ U_{Q'}\subseteq U_Q,\qquad
                |U_Q|\ge2 .
\end{equation}
Here and below $G-Q$ keeps all vertices. Call an assignment on $Q$
\emph{consistent} if it extends to all edges with the sole defect
at a vertex of $U_Q$. It can then put the defect anywhere in $U_Q$
by flipping a path. Equivalently it satisfies
\begin{equation}\label{eq:component}
             \bigoplus_{e\in\cut A} x_e=b(A)
     \quad\text{for every component $A\ne U_Q$ of $G-Q$.}
\end{equation}
This follows by summing on components for necessity and solving
along a spanning tree in each for sufficiency. In particular, a
consistent assignment on $Q$ extends consistently to any specified
$Q'\supseteq Q$ within the budget by moving the defect into $U_{Q'}$
before restricting. Restrictions are consistent as well. A fully
assigned star must satisfy its vertex equation, since an isolated
vertex cannot be $U_Q$.

Let $K$ have odd characteristic. Put $y_e=(-1)^{x_e}$ and
$\chi_A=\prod_{e\in A}y_e$ for edge sets $A$. The characters
form a basis for functions on the edge cube by the invertible
two-point change of basis on each edge. Products use symmetric
difference, denoted $\triangle$. Write $V_i$ for the span of
characters with $|A|\le i$. Call the least such $i$ for a function
its \emph{Fourier degree}. In particular $V_iV_k\subseteq V_{i+k}$.
The indicator of an assignment $\eta$ on $Q$ is
\begin{equation}\label{eq:indicator}
 I_{Q,\eta}=2^{-|Q|}\prod_{e\in Q}\big(1+(-1)^{\eta_e}y_e\big).
\end{equation}

\Needspace{7\baselineskip}
\begin{lemma}[Signed classes]\label{lem:fourier}
There is a linear map $\Phi_K$ on $V_D$ with $\Phi_K(1)\ne0$
such that
\begin{enumerate}
\item $\Phi_K(I_{Q,\eta})\ne0$ for $|Q|\le D$ exactly when
$\eta$ is consistent,
\item for $f\in V_i$ and $g\in V_k$ with $i+k\le D$,
$\Phi_K(f)=0$ implies $\Phi_K(fg)=0$.
\end{enumerate}
\end{lemma}
\begin{proof}
Group the indices $A$ of size at most $D$ by equality modulo
the cut space. For two indices in a class let $E=A\triangle B$.
Of the two vertex sets with boundary $E$ choose the one $X$
disjoint from $U_E$. Set $\sigma(A,B)=(-1)^{b(X)}$.
Equivalently, evaluate $\chi_A\chi_B$ on any full assignment
with the defect in $U_E$. For three indices in a class, put
the defect in $U_{A\cup B\cup C}$. Nesting shows that this evaluates
all three ratios correctly, proving
$\sigma(A,B)\sigma(B,C)=\sigma(A,C)$.

Choose one representative $A_0$ per class, using $\varnothing$
for its class, and map $\chi_A$ to $\sigma(A,A_0)$ times the
basis vector of that class. Within $V_i$, choose a reference index
of size at most $i$ in each class meeting this smaller set. Its image
is a nonzero signed basis vector even if $A_0$ lies outside the set.
Subtracting multiples of the reference character shows that the kernel
in $V_i$ is spanned by $\chi_A-\sigma(A,B)\chi_B$ with $|A|,|B|\le i$.
Multiplication by $\chi_C$, $|C|\le k$, translates both indices by
$C$ under symmetric difference. Their difference and its sign are
unchanged, and both new indices have size at most $i+k$. Linearity
proves (ii). This gives closure only within the degree budget.

If \eqref{eq:component} fails on a component $X$, pair the terms of
\eqref{eq:indicator} by symmetric difference with $\cut X\subseteq Q$.
The coefficients differ by the opposite of the class sign, so they
cancel. If the assignment is consistent, every cut contained in $Q$
has the prescribed sign on its side away from $U_Q$. For a cut
$E\subseteq Q$ this side is also the side away from $U_E$, because
$U_Q\subseteq U_E$. The coordinate of the empty class is therefore
$2^{-|Q|}$ times the number of cuts contained in $Q$. That number
is a power of two, being the size of a binary subspace, and is
nonzero in $K$.
\end{proof}

\begin{proof}[Lower half of Theorem~\ref{thm:degree}]
By treewidth duality \cite{ST}, $G$ has a bramble of order $w+1$, namely
a family of connected sets, pairwise intersecting or adjacent,
which cannot all be hit by $w$ vertices. If $6D+1\le w$, the sets
of the bramble avoiding the endpoints of $Q$, $|Q|\le3D$, lie in
one component of $G-Q$. Take it as $U_Q$. They remain pairwise
touching there, since no deleted edge meets them. The choices are
nested and cannot be singletons, since adding one vertex to the
endpoints still fails to hit the bramble.

Suppose the degree is $k\ge1$ and every name has support at most
$R\ge1$. Set $D=Rk$ and suppose $6D+1\le w$. Substitute the actual
functions of all names. Each formal monomial of degree $i$ now
lies in $V_{Ri}$. Definition and Boolean axioms vanish identically.
Each used input clause vanishes under $\Phi_K$ by the star test.
A nonzero formal polynomial multiplied by a symbol increases
formal degree by one, so Lemma~\ref{lem:fourier}(ii) applies at
every multiplication. Linear combinations preserve the kernel.
This contradicts $\Phi_K(1)\ne0$. Hence $w<6Rk+1$ and
$k\ge w/(6R)$. Also $k\ge1$ since there is no constant input
contradiction. Taking $R=2^d$ gives the lower bound.
\end{proof}

For arbitrary-degree proofs we will first compress products to
decision trees. A tree $T$ of depth $s$ on edge bits gives a function
$[T]_K\in V_s$ by summing the indicators of its paths ending in one.
Inconsistent repeated answers give zero. The sum over all paths is
one, by adding the two children at each split. If $2s\le D$, then
\begin{equation}\label{eq:tree}
 \Phi_K([T]_K)=0\quad\Longleftrightarrow\quad
            T\text{ has no consistent path ending in one}.
\end{equation}
If no such path exists, every summand vanishes under $\Phi_K$
by Lemma~\ref{lem:fourier}(i).
Otherwise let $I$ indicate a consistent one-path. Distinct leaves
are incompatible, so $I[T]_K=I$. If $\Phi_K([T]_K)$ were zero,
part (ii) would force $\Phi_K(I)=0$, contrary to part (i).
Thus the test is independent of the odd characteristic. An arbitrary
sum of unrelated terms need not have this property.

\section{From a grid restriction to a proof lower bound}\label{sec:switch}
Write $G_n=C_n\square C_n$ for the square torus. On odd side lengths
use unit charge at every vertex. We apply the grid switching lemma
of H\aa stad and Risse to products, and prove separately that the
resulting trees respect the arithmetic rules.

\subsection{Local consistency and the switching theorem}
For $G_H$ take $D=\lfloor H/64\rfloor$. Even after deleting $3D$
edges the rows and columns avoiding all their endpoints contain a
connected union of more than $3H^2/4$ vertices. Indeed at most $6D$
rows and as many columns are affected, leaving at most $(6D)^2$
vertices outside the union. The unique largest components give
\eqref{eq:nested}. For $|Q|\le D$ this definition of consistency
agrees with \cite[Definition~2.2]{HR}. In that convention delete
the endpoints of $Q$ and require an extension satisfying the
equations outside the remaining giant. Every small component
of $G_H-Q$ is outside this vertex giant, which proves necessity
of \eqref{eq:component}. Conversely move the defect into the
vertex giant. The defect location there is arbitrary.

We use the following form of \cite[Section~3 and Lemma~4.2]{HR}.
Let $n>H$ be sufficiently large odd integers and let $t,s$ be
positive integers. For an absolute constant $A$, if
\begin{equation}\label{eq:hr}
 n/H\ge A t\log^4 n,\qquad 1\le t\le s\le H/32 ,
\end{equation}
then there is a distribution of substitutions from $G_n$ to $G_H$.
Each large edge becomes a constant or a small edge bit, possibly
negated. The large vertex equations become identities except at
one distinct center per small vertex, where they become the
corresponding small equations. For any fixed nonempty list of trees of depth at
most $t$ the disjunction of the restricted trees has a representing
tree of depth at most $s$ except with probability at most
\begin{equation}\label{eq:tail}
                 \left(\frac{At\log^4 H}{n/H}\right)^{s/64}.
\end{equation}
Use the same distribution for every list, taking the auxiliary odd
count in that lemma nearest to $C H^2\log H$ with its prescribed
constant $C$. There is no factor for the number of members of a
list. The partitions into strips in \cite[Section~3]{HR} allow
unequal lengths differing by one.

We spell out the sense of representation, following the paragraph
after \cite[Lemma~2.9]{HR}. By complementation, for a conjunction
each consistent one-path forces every factor to one, and each
consistent zero-path forces some factor to zero. Forcing concerns
all branches of the factor whose union with the path is locally
consistent. It does not assert a Boolean identity on the full
smaller cube.

\subsection{Certifying multiplication and changes of field}
\begin{lemma}[Transfer to expanded proofs]\label{lem:transfer}
Fix a flat PCR refutation ending with the empty clause, using only
fields of odd characteristic. Let $n,H,t,s,A$ be as above, with
$s\le H/4096$ and $n/H\ge2At\log^4 n$. Suppose the input bits
have been expressed as Boolean
functions of edges of $G_n$ such that
\begin{enumerate}
\item every bit, including every gate evaluated by its definition,
has a chosen support of size at most $t$ on $G_n$,
\item each input clause follows after substitution from at most $b$
grid equations, and the union of the chosen supports of its bits
has size $a$, with $a+4b\le\lfloor H/128\rfloor$. The numbers $a,b$ may
vary with the clause.
\end{enumerate}
Then the number $T$ of written monomial occurrences in the refutation,
counting also one mask per target clause, satisfies
\[
             T\ge\left(\frac{n/H}{At\log^4 H}\right)^{s/64}
              \ge 2^{s/64}.
\]
\end{lemma}

\begin{proof}
The second inequality follows from $n/H\ge2At\log^4 n$.
Suppose the first fails, so that $T$ times the bound
in \eqref{eq:tail} is less than one. Query the chosen
support of each bit in a fixed order, reversing leaf labels for
its complement. We use the following bounds on the number of
small grid edges queried together. Each is at most $D=\lfloor H/64\rfloor$.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Local check & Edge budget\\
\midrule
Three paths and one disputed factor & $3s+t$\\
Input mask, its bits and its witnessing stars & $s+a+4b$\\
Gate mask and the bits of one gate & $s+3t$\\
Multiplication under a target mask & $3s$\\
\bottomrule
\end{tabular}
\end{center}

\hl{Bit semantics}
On the large grid suppress a forced query by retaining its unique
consistent child. For a support $Q$ of size at most
$t$, deleting its endpoints leaves at most $(2t)^2$ vertices outside
the large vertex giant. Fix any consistent assignment to the images
of $Q$ on the small grid. It extends with a single defect at any
vertex in the small vertex giant. There are more than $3H^2/4$
such choices, each with a different large center. Choose a small vertex whose corresponding
center lies in the large vertex giant, possible since
$(2t)^2<3H^2/4$. Lifting the completion gives just that large
defect. Hence the assignment to $Q$ follows a surviving path of
the large tree. On restriction, follow the known answer for a
constant or repeated query and interchange the branches for a
negated image. The induced answers are consistent on the small
grid. Thus the trimming in \cite[Definition~3.1 and Lemma~3.2]{HR}
retains this value. Write $B_z$ for the restricted tree of symbol
$z$. It gives the required bit whenever the images of its support
are assigned consistently.

\hl{One tree per product}
For every nonempty product, including each nonempty target mask,
apply \eqref{eq:tail}
to the list of negated factors. There are at most $T$ lists.
A union bound gives one restriction working for all of them,
even when factors or supports overlap. Complement the resulting
trees. Choose one representing tree $T_M$ per distinct product $M$
across all occurrences and fields. Use the constant one-tree for
the empty product and $B_z$ for a single symbol. Extend
$J_K(M)=[T_M]_K$ linearly to the span of the written monomials
and target masks. Fixing the choices ensures that collected terms
cancel correctly. Each line maps into $V_s$.

\hl{Multiplication}
For a written multiplication involving $M$ and $zM$ we claim
\begin{equation}\label{eq:multiply}
           \Phi_K\big(J_K(zM)-[B_z]_K J_K(M)\big)=0 .
\end{equation}
Take a path in each of $T_{zM},T_M,B_z$ whose union is consistent.
If the first label is one and either other label is zero, some
factor is forced to opposite values. If the first label is zero and
both others are one, its witness to falsity is either $z$ or a
factor of $M$, again giving opposite values. Each contradiction
can be tested by extending the union to the images of the
\emph{one disputed factor's} support. This uses at most $3s+t$
edges. There is no need to evaluate all the factors simultaneously.
Expand the three path partitions of unity together. Consistent
unions satisfy the label identity and all other contributions
vanish by conflict or Lemma~\ref{lem:fourier}(i). This proves
\eqref{eq:multiply}. In a formal polynomial, multiplication
by the same symbol sends distinct monomials to distinct monomials.
Thus every required $zM$ occurs on the product line and the
comparison extends by linearity to the whole line.

\hl{Axioms}
A consistent one-path of an input mask could be extended to all
its bit supports and the images of the relevant stars using at
most $s+a+4b\le D$ edges. Every surviving star holds, and each
factor has the required value. This contradicts (ii). The same
argument uses $s+3t$ edges for a defining clause, which holds
identically upon substitution. The trees for $z$ and $\bar z$
have opposite labels and \eqref{eq:multiply} for $z^2$ follows
by the same path comparison. Thus Boolean and complement axioms
also map to zero under $\Phi_K J_K$.

\hl{Conditional proofs and changes of field}
Suppose every earlier target mask maps to zero in each admissible
odd-characteristic field. In the current field let $P$ be the target mask and $g=J_K(P)$. We show
that $\Phi_K(gJ_K(f))=0$ for every certificate line $f$.
For earlier messages and axioms apply Lemma~\ref{lem:fourier}(ii).
A falsifying unit has false indicator opposite to a factor of $P$,
so its product with $g$ maps to zero by the same path comparison.
Linear combinations are immediate. For multiplication by $z$ use
\[
 gJ_K(zf)=g\big(J_K(zf)-[B_z]_KJ_K(f)\big)
                  +[B_z]_K\big(gJ_K(f)\big).
\]
The first parenthesis is in the kernel by \eqref{eq:multiply},
the second by induction. Each has Fourier degree at most $2s$.
Both further products are within $3s\le D$, so the filtered
multiplication rule applies. At the final line $1$ we get
$\Phi_K(g)=0$. By \eqref{eq:tree} the target has no consistent
one-path. The same tree therefore vanishes under the test in all
fields of odd characteristic, regardless of the coefficients used
in this certificate.
This completes the induction on messages. The terminal empty
clause would have $\Phi_K(1)=0$, a contradiction.
\end{proof}

\section{All depths on one split torus}\label{sec:torus}
We prove Theorem~\ref{thm:torus}. Every row and column of the torus
lifts to a cycle containing both vertices at each of its sites.
The unions of one row and one column form a bramble of order at
least $L$, since fewer vertices miss some row and some column.
Processing whole columns of length $L$ in order leaves $O(L)$
crossing edges at any time, including the wrap-around. The next
vertex together with all processed vertices having a neighbor still
to come gives a path decomposition. Hence $\tw(B(L,P))=\Theta(L)$.
The upper bound follows from Theorem~\ref{thm:degree} and the
$\log N$ lower bound from charging the input.

\subsection{Routing before switching}
The loss in \eqref{eq:tail} would depend on the original side if we
applied switching immediately. Instead we first choose an intermediate
torus whose side is polynomial in the desired lower-bound exponent.
The following observation will be used twice.

\Needspace{8\baselineskip}
\begin{lemma}[A routing estimate]\label{lem:hits}
Represent the vertices of a grid of maximum degree four by pairwise
vertex-disjoint connected subgraphs, each with a designated vertex.
Each grid adjacency has its own interface of edges directly joining
the two subgraphs. Route it between their designated vertices,
using only internal edges of those subgraphs and one edge of its
interface. No other route uses that interface.

Sample independent random objects, one per vertex and one per
interface. The portion of each route at a vertex is determined
by that vertex's object and the incident interface objects. Its
crossing is determined by its interface object. Suppose every
physical edge has probability at most $p$ of being used by any
given route. For a set $Q$ of physical edges fixed before sampling,
the number $Z$ of distinct routes meeting $Q$ satisfies
\begin{equation}\label{eq:hits}
           \Pr[Z>20k]\le 5(eC p |Q|/k)^k,\qquad k\ge1 ,
\end{equation}
with $C=4$ and integer $k$.
\end{lemma}
\begin{proof}
Assign each interface edge to one endpoint. Mark a vertex when a
route hits an edge of $Q$ assigned there, including internal edges.
Write $I_v$ for the mark indicator. Each internal edge lies on
at most four possible routes, so $\sum_v\Pr[I_v=1]\le4p|Q|$.
Also $Z\le4\sum_v I_v$. Color the grid properly with five colors.
Within a color the marks are independent because the sets of
random objects are disjoint. If $Z>20k$, some color has more
than $k$ marks. For independent indicators with mean sum $\mu$,
the expected number of marked $k$-subsets is at most $\mu^k/k!$.
Use $k!\ge(k/e)^k$ and sum over the five colors.
\end{proof}

Route a grid bit by adding it modulo two on all edges of its path,
with cancellations on overlaps. Its divergence is supported at the
two ends. Since the target grid has odd order, a constant flow can
correct any original odd charge vector to one unit at each designated
vertex. Indeed their difference has even total. The resulting
substitution makes each original star either an identity or a
single grid star, with each physical edge depending on at most four
routed bits. The constant flow may depend on the routes but contributes
no variables to the support.

\begin{proposition}\label{prop:torroute}
On $B(L,P)$ with odd total charge, consider mixed proofs using
only odd characteristics. Let $R\ge1$ bound the support size of
each name. For sufficiently large absolute $C_1,C_2$, if an integer $u$ satisfies
\begin{equation}\label{eq:target}
              u\ge C_1\log N,\qquad L\ge C_2 R u\log^4(2+u),
\end{equation}
then the mixed cost is at least $2^{cu}$ for some $c>0$.
\end{proposition}
\begin{proof}
Undo the split first. Keep each external edge variable, and solve
one of the two vertex equations for the internal edge bit. This
leaves the other equation as the torus equation with the combined
charge. Each set of $R$ bits now involves at most $2R$ rectangular
edges.

Let $k=\lceil R/u\rceil$. Choose an odd side $n$ nearest to
\[
                  C_3 u\min(R,u)\log^4(2+u).
\]
After choosing $C_3$ take $C_2$ sufficiently large for $kn\le L$,
using $k\min(R,u)\le2R$. Partition each cyclic dimension as evenly
as possible into $n$ consecutive intervals, each of length at least
$k$. In every resulting rectangle choose an independent uniform
center. Across each horizontal interface choose a uniform crossing
row, independently. Inside each endpoint rectangle follow this row
to the center column, then that column to the center. For vertical
neighbors interchange rows and columns. Treat the intervals as
paths internally, also at the seam.

For each incidence a fixed horizontal edge of a horizontal route
requires its row to have been chosen, and a vertical edge requires
its column to be the center column. The transposed bounds hold on
vertical routes. Thus $p\le1/k$ in Lemma~\ref{lem:hits}. The flow
construction above expresses each input bit by at most eight grid
bits, so the input condition of Lemma~\ref{lem:transfer} holds
with $a\le24$ and $b\le1$ for large $H$.

If $R\le u$, the support of each name is now at most $8R$.
If $R>u$, apply \eqref{eq:hits} to its fixed set of at most $2R$
rectangular edges with tail parameter $\lceil C_4u\rceil$.
Since $R/k\le u$, taking $C_4$ large gives failure probability
$2^{-\Omega(u)}$ for a support bound $O(u)$. Fix the entire
written proof and one original support for every name before
routing. There are at most as many names as the cost, including
intermediate gate outputs. For cost below $2^{cu}$ a union bound
therefore gives one routing with $t\le C_5\min(R,u)$ for all bits
if $c$ is small. This step requires no independence between the
failure events of different names.

Take $s=\lceil C_6 u\rceil\ge t$, then $H$ odd of order a sufficiently
large constant times $s$ so $s\le H/4096$. Finally take $C_3$ large
enough for $n/H\ge2At\log^4 n$, since $\log n=O(\log(2+u))$.
These choices work for all sufficiently large $u$.
Lemma~\ref{lem:flatten} makes the proof flat with at most
$(2+2^{cu})^{C_7}$ counted objects. Lemma~\ref{lem:transfer}
requires at least $2^{s/64}$. Decreasing $c$ gives the contradiction.
\end{proof}

Set $R=2^d$ and $u=\lfloor c_0x/\log^4(2+x)\rfloor$ with $c_0$
small. The second inequality of \eqref{eq:target} holds whenever
$u\ge1$. If the first fails, the input cost already gives the
required estimate. This proves \eqref{eq:curve}. For polynomial
cost, $x/\log^4(2+x)=O(\log N)$. For large $x$ the left side is
at least $\sqrt{x}$, whence $\log(2+x)=O(\log\log N)$. Substitution
gives $x=O((\log N)(\log\log N)^4)$. The upper bound works at
$x=O(\log N)$, proving the stated window when $P=L$.

\subsection{The depth-zero endpoint}
Short detours also enter the ordinary PCR bounds reported in
\cite{PS}. Here we use them to control all written products
and conditional target masks simultaneously, even across fields.
Each edge of the split torus lies on a cycle
of length at most eight. Lift a unit square, using internal edges
where its two consecutive external edges meet different halves.
For an internal edge choose a square with one incident edge incoming
and the other outgoing there. Fix such a cycle for each edge.

Independently mark edges with probability $1/2$. Select a marked
edge exactly when there is no other mark at distance at most $20$
in the line graph. Give each selected edge an independent uniform
bit. Selection has probability at least an absolute positive
constant by bounded degree. The detours on the chosen cycles
are edge disjoint and contain no selected edge. After removing
the selected edges the residual graph is connected, and absorbing
the fixed bits at their endpoints keeps odd total charge.

Put $D=\lfloor L/100\rfloor$ and assume $L$ is large.
After deleting any further $3D$ edges there is still a unique
component containing more than three quarters of the vertices.
Indeed, in the original graph delete these further edges and each
selected edge whose detour they meet, at most $6D$ deletions in
total. The rows and columns avoiding the endpoints of the deletions
form a connected union missing at most $(12D)^2$ sites. Its
connections lift to the residual graph along the intact detours.
The large components are nested, so \eqref{eq:nested} holds.

This argument also covers names supported on at most one original bit.
Evaluate every such name as a constant or a literal before restricting.
Defining clauses become identities, and this substitution is exact on
all assignments. Discard identically zero products. In a remaining
product mentioning $m$ distinct original bits, greedily choose
$\Omega(m)$ factors with pairwise distances greater than $40$.
Their events of being set to zero are independent and each has
probability bounded below. A product on more than $\lfloor D/4\rfloor$
bits therefore survives with probability at most $2^{-\Omega(L)}$.
Count every written monomial and target mask after flattening.
If the original cost is less than $2^{cL}$ with $c$ small, one
restriction kills all these wide products. Each survivor now has
an exact tree of depth at most $\lfloor D/4\rfloor$ on residual
bits. Killed products have the zero-tree. We may use the
component test because every surviving input falsity mask forbids
a wrong assignment to a full residual star. Multiplication
holds as an actual identity of functions. The conditional-proof
argument of Lemma~\ref{lem:transfer}, using \eqref{eq:tree} on
the residual graph, gives the same contradiction. This completes
Theorem~\ref{thm:torus}.

\section{Locating the transition at a chosen scale}\label{sec:scale}
We prove Theorem~\ref{thm:scales}. A long rectangle alone cannot
give a depth close to $\log N$ since its shorter side is at most of
order $\sqrt N$. We increase the number of edges crossing each
interface, using a butterfly network \cite{Leighton} to distribute
the dependence of a name among the sites of a smaller square.

\subsection{The graph and its parameters}
Put $u=\lceil jv\rceil$, $q=2^h$ the least power of two at least
$\max(1,R/u)$, and take $L$ odd nearest to $C_0u\min(R,u)v^4$.
Let
\begin{equation}\label{eq:length}
             P=\max\left\{L,\left\lceil
                   \frac{2^j}{q(h+1)L}\right\rceil\right\}.
\end{equation}
The absolute constant $C_0$ will be fixed in the switching argument.
Replace each site of the rectangular torus by the following network.
It has layers $0,\ldots,h$, each indexed by binary words of length
$h$. A step into layer $i$ sets bit $i$ to either value and leaves
the other bits unchanged. Use the edges as undirected in the graph.
Connect equal layer-zero words at adjacent sites. Call these $q$
entrances the ports. For $h=0$ use just one vertex at each site.
The resulting graph $D_0$ is simple, connected and has degree at
most six.

\Needspace{7\baselineskip}
\begin{lemma}[Load in one network]\label{lem:load}
Route from a uniform port to an independent uniform output by
writing its bits in order. The position at every layer is uniform,
and every particular directed step between consecutive layers is
used with probability $1/(2q)$. If a two-coloring cuts $r_0$ internal
edges, the minority color at the ports occupies at most $r_0/2$
ports.
\end{lemma}
\begin{proof}
At layer $i$ the first $i$ bits come from the output and the rest
from the port. Specifying the edge entering layer $i$ fixes
$h-i+1$ input bits and $i$ output bits. If the minority count is
$m$, the probability that the endpoint colors differ is at least
$m/q$, by independence. This event entails crossing a cut edge
and hence has probability at most $r_0/(2q)$. At $h=0$ the
minority count is zero.
\end{proof}

\hl{Cubic graph}
For $q=1$ use the split of Theorem~\ref{thm:torus}.
For $q>1$, replace each vertex of $D_0$ by a triangle and each
edge by all nine edges between its two triangles. The resulting
simple graph stays connected after deletion of any two vertices,
since each triangle retains a vertex. Now replace each of its
vertices by a cycle with one position per incident edge in a fixed
cyclic order, and attach each edge to its position. This gives
a simple cubic graph $B$ in which every old vertex of $D_0$ has
a connected block of bounded size. The intact cycles after up to
two vertex deletions are connected through the graph of intact
vertices before the cycle replacement. If one cycle is damaged,
each surviving position leads to an intact cycle. If two are
damaged, each remaining path has at least two positions, and
at most one leads to the other damaged cycle by simplicity.
This proves three-vertex-connectivity.

For the split when $q=1$, if two deleted vertices are in different
rows, each row cycle stays connected after the deletions and an
intact column meets them all. Use columns instead for different
columns. When both halves of one site are deleted, the other rows
are intact and each remaining site of the damaged row meets an
intact column. These arguments also cover a single deletion.

\hl{Length}
The graph has $\Theta(q(h+1)LP)$ vertices. When $R\le u$, the
square part has size polynomial in $j$. When $R>u$ we have
$h+1=O(j)$ and
\begin{equation}\label{eq:count}
   q(h+1)L^2=O(Rj u^3v^8)=O(R j^4v^{11})=O(2^j).
\end{equation}
Thus \eqref{eq:length} gives $\Theta(2^j)$ vertices also when the
square already has comparable size. The literal count is twelve
per vertex and each bit occurs four times at each endpoint.

\subsection{Treewidth and the upper bound}
We verify
\begin{equation}\label{eq:tw}
                 \tw(B)=\Theta(qL)=\Theta(Rjv^5).
\end{equation}
Process one length-$L$ column at a time, finishing one network
before starting the next. There are $O(qL)$ external edges crossing
a cut and $O(q(h+1))$ further edges incident with the active
network, including its blocks. Since $h+1=O(L)$ the path
decomposition used for the split torus gives the upper bound.

For the lower bound give weight one to a chosen representative
of each port block and zero to other vertices. Consider a red-blue
cut of $r$ edges of $B$. Choose the color of each block from its
representative, arbitrarily chosen for a non-port. At most $r$
blocks are nonconstant, since each is connected. The induced cut
of $D_0$ has $O(r)$ edges. Each edge between constant blocks of
opposite colors requires a cut edge, and the nonconstant blocks
have bounded degree in $D_0$.

Give each site the majority color of its ports, breaking ties
arbitrarily. By Lemma~\ref{lem:load} altogether $O(r)$ ports
disagree with their site. If $b_0$ grid adjacencies change site
color, $qb_0=O(r)$, since each of their matching edges either
crosses the induced cut or meets a disagreeing port, and a port
occurs in four matchings. For $r<cqL$ with $c$ sufficiently small,
$b_0<L$. At most $b_0/2$ rows and as many columns can be
nonconstant, as a nonconstant cycle has at least two changes.
All constant rows and columns have one common color by intersection.
Hence the total port weight of the opposite color is
\[
                 O(r+qb_0^2)=O(r+r^2/q)<qLP/4
\]
on reducing $c$. This includes $P=L$.

Any tree decomposition has a bag whose deletion leaves components
of at most half the total weight. Assign each weighted vertex to
one bag containing it and take a weighted centroid of the tree.
Each remaining graph component has all its bags off the centroid
in one tree component. Isolate the bag vertices by deleting at
most three edges per vertex. Each remaining component, including
each isolated vertex, has at most half the weight. Group components
until first reaching a quarter, thus obtaining at most three
quarters. The cut estimate forces bag size $\Omega(qL)$, proving
\eqref{eq:tw}. Theorem~\ref{thm:degree} now gives polynomial cost
and degree $O(j)$ at depth $\lceil\log(Rv^5)\rceil+O(1)$.

\subsection{Reducing a large support}
First project the cubic graph to $D_0$. Keep one external edge
per old adjacency, setting the others to zero. Within each block
solve towards a root along a spanning tree, setting unused internal
edges to zero. All equations become identities except for the root
equation, carrying the total charge of that block. The root
equation and each internal bit use only the retained external bits
incident to the block. Since $D_0$ has maximum degree six, we can
take $C_1=6$ as a support bound per original bit. This includes
the two-vertex split. A change to any convenient odd-total charge
vector is absorbed by a constant flow.

Project the rectangle to the first $L$ consecutive columns, moving
all charges to this square first. For $P>L$ the new seam between
last and first columns is realized by paths through the extra
columns, one per row and port index. Give every edge of a path
the same seam bit and all other edges in extra networks the value
zero. The paths are disjoint, and every additional equation is
then an identity. When $P=L$ no change is needed. A fixed support
of size $R$ still involves at most $C_1 R$ bits in the square of
networks.

Independently for each grid edge choose a uniform matching index,
and for each site a uniform common output. At each end of the
matching edge follow the butterfly path from its port to the
chosen output. Add the routed bits and correct charges by a
constant flow as in Section~\ref{sec:torus}. Each equation becomes
an identity or a single unit-charge star on $G_L$. Each physical
edge of the square of networks carries at most four routed bits.
Thus an original bit uses at most $6\cdot4=24$ grid bits. Each
three-literal input clause satisfies the hypothesis of
Lemma~\ref{lem:transfer} with $a\le72$ and $b\le1$ for large $H$.
For $R\le u$ the networks are singletons and all name supports
have size $O(R)$. Otherwise
Lemma~\ref{lem:load} gives $p\le1/q$ for Lemma~\ref{lem:hits},
including the matching edges. The bound $R/q\le u$ and a tail
parameter $\lceil C_2 u\rceil$ with $C_2$ large give support $O(u)$
except with probability $2^{-\Omega(u)}$ per name. Sharing an
output at a site does not affect the independence between sites
of the same color.

Apply this estimate to the image of each preselected support,
counting distinct routes. If the proof costs less than $2^{cu}$,
one routing works for all names by a union bound for small $c$.
We can take $t=O(\min(R,u))$, $s=\lceil C_3u\rceil\ge t$ and
$H$ odd of order $C_4u$ with $s\le H/4096$. Finally choose $C_0$
so that $L/H\ge 2At\log^4 L$. This is possible since
$\log L=O(v)$, with the leading bound independent of the fixed
choice of $C_0$ for large $j$. The input support condition holds
for large $H$. Lemmas~\ref{lem:flatten} and~\ref{lem:transfer}
require $(2+2^{cu})^{O(1)}\ge2^{s/64}$, impossible for sufficiently
small $c$. This proves Theorem~\ref{thm:scales}.

\begin{corollary}[Worst case at a treewidth scale]\label{cor:width}
Take $jv^5\le W\le 2^j/(j^3 v^6)$ and $N=\Theta(2^j)$.
On connected simple graphs of bounded degree and treewidth $O(W)$,
every odd-total-charge Tseitin instance admits a polynomial-cost
single refutation in any one fixed field at depth $\log(W/j)+O(1)$.
There is a cubic family of treewidth $\Theta(W)$ on which, for
each fixed polynomial budget and all sufficiently large $j$,
mixed proofs over odd characteristics within that budget require
depth greater than $\lfloor\log\lfloor W/(jv^5)\rfloor\rfloor$.
\end{corollary}
\begin{proof}
Use Theorem~\ref{thm:degree} with $2^d$ of order $W/j$ for the
upper bound. For the lower bound take $R=\lfloor W/(jv^5)\rfloor$
in Theorem~\ref{thm:scales}. Then $2^{\Omega(jv)}$ exceeds any
fixed polynomial in $N$ eventually.
\end{proof}

To see the effect of the width parameter, write $m=W/(jv^5)\ge1$.
Since $m/2\le\lfloor m\rfloor\le m$, the separation between the
sufficient and excluded depths in Corollary~\ref{cor:width} is
\[
  \log(W/j)-\lfloor\log\lfloor m\rfloor\rfloor+O(1)
        = 5\log v+O(1).
\]
The upper bound works on the full bounded-degree class at this
width. The lower bound only needs one family in the class.

\clearpage
\section{What logarithmic depth permits on general inputs}\label{sec:frege}
The previous constructions concern parity inputs. For arbitrary
CNFs we can compare proof systems by measuring depth relative to
the size of a \emph{given} proof. Use a fixed Frege system over
the De Morgan basis, writing $A\to B$ for $\neg A\lor B$. For a
CNF $F$ we take the Frege conclusion to be $\neg\bigwedge F$ with
balanced binary conjunctions and disjunctions. An empty input
clause gives an immediate refutation.

\begin{proposition}[Replay in a chosen field]\label{prop:replay}
Suppose a CNF of maximum width $r$ has a mixed proof of cost $S$
and definition depth $d$. In any one fixed finite field it has a
single proof of polynomial cost in $2+S$, degree $O(r+1)$, and
definition depth at most $d+O(\log(2+S))$.
\end{proposition}
\begin{proof}
Flatten by Lemma~\ref{lem:flatten}. Temporarily regard the original
gates as fresh propositional letters and their definitions as
additional input clauses. Write $F^+$ for this enlarged CNF. We use
two standard proof simulations, recording where size and depth
enter.

\hl{From certificates to a formula proof}
Frege polynomially simulates polynomial calculus over a fixed
finite field \cite[Section~7.9]{BN}. To see the encoding explicitly, give each symbol $u$ a variable
$X_u$. For each clausal premise mask $\prod_i u_i$ use the clause
$\bigvee_i\neg X_{u_i}$, whose ordinary PC polynomial is precisely
the translated mask. The two clauses
$\neg X_z\lor\neg X_{\bar z}$ and $X_z\lor X_{\bar z}$ give
$X_z X_{\bar z}$ and $(1-X_z)(1-X_{\bar z})$. Their difference
is $X_z+X_{\bar z}-1$. After the Frege translation substitute $z$
and $\neg z$ for the pair. The two extra clauses become tautologies
with short proofs and double negations can be removed locally. The simulation applies to each
refutation with premises the available clauses and the units
falsifying its target. By the propositional deduction theorem
discharge just those units to obtain the target clause from the
available premises. Concretely, prefix each line of the local
proof with the implication from the conjunction of units, using
the fixed implication and modus ponens derivations. This incurs
polynomial cost. Earlier messages are used as already proved
lines, so local translations are appended once each. A final
discharge of $F^+$ gives a Frege proof of $\neg\bigwedge F^+$
of size polynomial in $2+S$. Use balanced binary conjunctions and
disjunctions in this conclusion, of depth $O(\log(2+S))$.

\hl{From balanced formulas to clauses}
Reckhow's proof balancing theorem \cite[Lemma~4.4.14]{Krajicek}
in the form of \cite[Theorem~1.1]{Filmus} preserves that conclusion
and bounds the depth of every line by the conclusion depth plus a
logarithmic term in proof size, with polynomial overhead. Set
any extra propositional letters to constants. Give each distinct
compound subformula a gate, identifying equal subformulas. With the original
gate letters as leaves this adds only $O(\log(2+S))$ levels.

Derive the truth bit of each line in order. For an axiom instance
use only the gates of its fixed axiom pattern, treating substituted
formulas as input bits. For modus ponens use the fixed gate
pattern of $\neg A\lor B$ and the known truth bits of $A$ and
$A\to B$. Finite enumeration gives constant width. For each clause
of $F^+$ derive the implication from each literal to the clause
output. A negative literal uses the corresponding negation gate.
At each disjunction, either child implies the parent by a gate
clause. Resolve along the path from each leaf to the root to get
a binary implication, then resolve the original clause against
these implications. A positive unit already gives its truth bit.
This uses width at most $\max(r,3)+O(1)$. Propagate through the
balanced conjunction to contradict the Frege conclusion bit.
Lemma~\ref{lem:flatten} translates this one resolution deduction
to PCR over the chosen field. All gate clauses remain paid premises.
\end{proof}

\clearpage
\begin{corollary}[Propositional interpretation]\label{cor:frege}
For each fixed $c>0$, Frege polynomially simulates mixed
refutations satisfying $d\le c\log(2+S)$. The polynomial may
depend on $c$. Conversely, for some fixed $c_0$, single refutations
in any one fixed finite field with $d\le c_0\log(2+S)$ polynomially
simulate Frege.
With unrestricted acyclic definitions both the single-field and
mixed systems are polynomially equivalent to extended Frege.
\end{corollary}
\begin{proof}
Fix $c$ before considering a proof. The clausal proof constructed
above has depth of definitions at most $(c+C)\log(2+S)$ for a
fixed $C$. Unfold each name into a formula of the original bits.
Each gate in the chosen basis repeats its inputs at most a constant
number of times, so the formula size is $(2+S)^{O(c+1)}$.
Each substituted gate clause has a short Frege proof by a fixed
tautology schema. Simulate the resolution steps on the substituted
clauses, then discharge the input clauses as above.

Conversely, balance a Frege proof of size $M$ of $\neg\bigwedge F$
and apply the second half of the construction directly with $F$
as input. The resulting definition depth is $O(\log(2+M))$.
If needed, repeat a paid axiom before the last line so that the
output cost $S$ is at least $M$. This keeps cost polynomial and
gives the claimed bound with a single constant $c_0$.

Without a depth bound the clausal proof is an extended resolution
proof up to replacing each binary truth table by a fixed number
of standard extensions and local deductions. Conversely the usual
extension axioms are binary gate definitions up to the same
constant overhead. Use Lemma~\ref{lem:flatten} and the classical
equivalence of extended resolution and extended Frege \cite{CR,BN}.
\end{proof}

The depth constant is uniform over the family. Allowing a new
constant for each finite proof would impose no depth restriction.
Replay assumes a proof as input and gives no polynomial size bound
for arbitrary contradictions. Together with
Theorem~\ref{thm:scales} it shows why the depth of the definitions
matters even if a proof may make as many inference steps as its
size permits. On those inputs a change from characteristic two
to odd characteristic can require nearly $\log N$ layers of
definitions to keep polynomial cost.

\Needspace{14\baselineskip}
\phantomsection\addcontentsline{toc}{section}{Funding}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\phantomsection\addcontentsline{toc}{section}{AI use declaration}
\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.
\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\bibsep}{4.2pt}

\endgroup
\end{document}